\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Error-prone easiness of the polynomial hierarchy with exponential errorless hardness of NP: a relativized world},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\cG}{\mathcal{G}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\PH}{\mathrm{PH}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\UP}{\mathrm{UP}}
\newcommand{\DistPH}{\mathrm{DistPH}}
\newcommand{\DistNP}{\mathrm{DistNP}}
\newcommand{\HeurP}{\mathrm{HeurP}}
\newcommand{\AvgP}{\mathrm{AvgP}}
\newcommand{\BPTIME}{\mathrm{BPTIME}}
\newcommand{\adv}{\mathrm{adv}}
\newcommand{\Hid}{\mathrm{Hid}}
\newcommand{\Inf}{\mathrm{Inf}}
\newcommand{\Rev}{\mathrm{Rev}}
\newcommand{\Bad}{\mathrm{Bad}}
\newcommand{\Samp}{\mathrm{Samp}}

\newcommand{\bits}{\{0,1\}}
\newcommand{\E}{\mathbb{E}}

\title{Error-prone easiness of the polynomial hierarchy with exponential errorless hardness of NP: a relativized world}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Hirahara and Nanashima (CCC 2022) constructed, for each constant $a>0$, an oracle relative to which NP is easy on average with errors but has no errorless heuristic circuits of size $2^{an/\log n}$, and asked whether the polynomial hierarchy can replace NP on the easy side; their FOCS 2021 paper has worlds where the hierarchy is easy on average without errors. We construct one oracle $O$ with $\DistPH^O\subseteq\HeurP^O$ relative to which a language in $\NP^O$ has no errorless heuristic circuits of size $2^{\lfloor n/10\rfloor}$. Relative to the same oracle, a hitting set generator and auxiliary-input one-way functions and pseudorandom generators exist against circuits of size $2^{cn}$ for every $c<1/3$, and a language in $\UP^O$ is outside randomized time $2^{cN}$ for every $c<1/10$. The last item refutes their Conjecture~5, which says that for every oracle, if NP is easy on average with errors then UP is in randomized time $2^{O(n/\log n)}$.
\end{abstract}

\noindent{\small\emph{This note is a preprint. Its results may later be combined into a longer paper on relativized worlds in average-case complexity.}}

\section{Introduction}

A distributional problem is a pair $(L,D)$ of a language $L$ and a family $D=\{D_n\}_{n\ge1}$ of distributions, $D_n$ on $\bits^n$; it is in $\DistPH$ if $L\in\PH$ and $D$ is the output distribution of a randomized polynomial-time sampler on input $1^n$. The pair is in $\HeurP$ if there is a deterministic algorithm $B(x,\delta)$, running in time polynomial in $|x|+1/\delta$, with $\Pr_{x\leftarrow D_n}[B(x,\delta)\neq L(x)]\le\delta$ for every $n$ and every $\delta\in(0,1)$. An \emph{errorless heuristic} for $(L,D_n)$ with failure probability $\varepsilon$ outputs $L(x)$ or the symbol $\bot$ on every $x$ in the support of $D_n$, and outputs $\bot$ with probability at most $\varepsilon$ over $x\leftarrow D_n$; $\AvgP$ and $\AvgP/\mathrm{poly}$ ask for such heuristics for every $\varepsilon\in(0,1)$, in time, respectively circuit size, polynomial in $n$ and $1/\varepsilon$. These are the definitions of~\cite[Section~3.1]{HN22}; all of them relativize, the sampler and the algorithms receiving the oracle. The two notions of easiness differ in whether the algorithm knows when it fails, and whether they coincide for NP is a central question of average-case complexity. An oracle relative to which one statement holds and another fails shows that no relativizing argument derives the second from the first, so a proof would need non-relativizing techniques.

Hirahara and Nanashima~\cite[Theorem~4]{HN22} proved in 2022 that the two notions cannot be shown equivalent for NP by relativizing arguments: for every constant $a>0$ there is an oracle $O$ with $\DistNP^O\subseteq\HeurP^O$ and $\DistNP^O\not\subseteq\mathrm{AvgSIZE}^O[2^{an/\log n}]$ (no errorless heuristic circuits of that size), relative to which a hitting set generator and auxiliary-input one-way functions, pseudorandom generators and pseudorandom functions exist against circuits of that size. They wrote that it was unclear whether their argument extends beyond NP, even to $\Pi_2^p$, and posed~\cite[Question~4]{HN22}: is there an oracle $O$ with $\DistNP^O\not\subseteq\AvgP^O/\mathrm{poly}$ and $\DistPH^O\subseteq\HeurP^O$, or does a relativizing proof give $\DistPH\subseteq\HeurP\Rightarrow\DistNP\subseteq\AvgP/\mathrm{poly}$? They also wrote that they could not raise the bound $2^{o(n/\log n)}$ to $2^{o(n)}$ and conjectured~\cite[Conjecture~5]{HN22}: for every oracle $O$, if $\DistNP^O\subseteq\HeurP^O$ then $\UP^O\subseteq\BPTIME^O[2^{O(n/\log n)}]$. Here $\DistNP$ is defined like $\DistPH$ with $L\in\NP$, $\UP$ is the class of languages decided by nondeterministic polynomial-time machines with at most one accepting path on every input, and $\BPTIME[T]$ is the class of languages decided by randomized machines in time $T$ with error probability at most $1/3$ on every input.

This note gives the oracle of Question~4, with exponential bounds, and a relativized counterexample to Conjecture~5. Logarithms are to base~2. An \emph{$O$-oracle circuit} has AND, OR, NOT and oracle gates of unbounded fan-in, and its \emph{size} is its number of wires; an oracle gate asks the string carried by its input wires in order (a gate with no input wire asks the empty string, which encodes no query and is answered $0$, Section~\ref{sec:oracle}); a randomized circuit has additional inputs that receive independent uniform bits. For a family of functions $G_z:\bits^n\to\bits^{4n}$, $z\in\bits^n$, and a randomized oracle algorithm $A$ with inputs $(z,y)\in\bits^n\times\bits^{4n}$, write
\[
\adv_z(A):=\Pr_{x}\bigl[A^O(z,G_z(x))=1\bigr]-\Pr_{y}\bigl[A^O(z,y)=1\bigr],
\]
with $x$ uniform in $\bits^n$, $y$ uniform in $\bits^{4n}$, and the probabilities also over the coins of $A$.

\begin{theorem}\label{thm:main}
There are an oracle $O$, functions $G_z:\bits^n\to\bits^{4n}$ for $z\in\bits^n$, $n\ge1$, such that $G_z(x)$ is computable from $(z,x)$ in polynomial time with oracle $O$, and languages $L_V,L_G,L_U$ with the following properties.
\begin{enumerate}[(a)]
\item \emph{(The hierarchy is easy on average with errors.)} $\DistPH^O\subseteq\HeurP^O$.
\item \emph{(Errorless hardness.)} $L_V\in\NP^O$, and for every sufficiently large $n$ no $O$-oracle circuit of size at most $2^{\lfloor n/10\rfloor}$ is an errorless heuristic with failure probability at most $1/4$ for $L_V$ under the uniform distribution on $\bits^n$. Also $L_G:=\bigcup_n\{G_z(x):z,x\in\bits^n\}\in\NP^O$, and for every $c<1/3$ and every sufficiently large $n$ no $O$-oracle circuit of size at most $2^{cn}$ is an errorless heuristic with failure probability at most $1/4$ for $L_G$ under the uniform distribution on $\bits^{4n}$.
\item \emph{(Auxiliary-input pseudorandom generator.)} For all reals $c,\beta>0$ with $3c+4\beta<1$ and every sufficiently large $n$, every randomized $O$-oracle circuit $A$ of size at most $2^{cn}$ with inputs $(z,y)\in\bits^n\times\bits^{4n}$ has some $z\in\bits^n$ with $|\adv_z(A)|<2^{-\beta n}$. (\emph{Auxiliary-input}: the security holds for some $z$ of each length, not for a random $z$.)
\item \emph{(Hitting set generator.)} For every $c<1/3$ and every sufficiently large $n$, every $O$-oracle circuit of size at most $2^{cn}$ that accepts more than half of $\bits^{4n}$ accepts $G_z(x)$ for some $z,x\in\bits^n$.
\item \emph{(Auxiliary-input one-way and pseudorandom functions.)} For every $c<1/3$ there is $\beta>0$ such that for every sufficiently large $n$ every randomized $O$-oracle circuit $I$ of size at most $2^{cn}$ has some $z\in\bits^n$ with $\Pr_x[G_z(I(z,G_z(x)))=G_z(x)]<2^{-\beta n}$, the probability also over the coins of $I$. For every $c<1/7$ there is $\beta>0$ such that the functions $F_z:\bits^n\times\bits^n\to\bits$ of Section~\ref{sec:oracle}, computable in polynomial time with oracle $O$, satisfy: for every sufficiently large $n$, every randomized $O$-oracle circuit $A$ of size at most $2^{cn}$ with input $z\in\bits^n$ and additional oracle gates for a function $g:\bits^n\to\bits$ has some $z$ with
$\bigl|\Pr_u[A^{O,F_z(u,\cdot)}(z)=1]-\Pr_\phi[A^{O,\phi}(z)=1]\bigr|<2^{-\beta n}$,
where $u$ is uniform in $\bits^n$, $\phi$ is a uniformly random function, and the probabilities are also over the coins of $A$.
\item \emph{(Conjecture~5 fails relative to $O$.)} $L_U\in\UP^O$, and $L_U\notin\BPTIME^O[2^{cN}]$ for every $c<1/10$, where $N$ is the input length.
\item \emph{(No probabilistically checkable proofs with honest provers in the hierarchy.)} $L_V$ and its complement do not both have PCP systems, in the sense of Definition~\ref{def:pcp} below, with honest oracles in $\PH^O$. By a theorem of Hirahara and Santhanam (Section~\ref{sec:pcp}), if every language in $\PH$ had such a system with an honest oracle in $\PH$, then $\DistPH\subseteq\mathrm{HeurBPP}$ would imply $\DistPH\subseteq\mathrm{AvgBPP}$.
\end{enumerate}
\end{theorem}

\paragraph{Scope.} One oracle serves every item and every admissible constant. Items (b)--(e) are asymptotic: each holds for all $n\ge n_0$ with $n_0$ depending on the oracle and on the constants, and no bound on $n_0$ is given. In (f) the proof shows that each machine fails on some input of every length $5n$ with $n\ge n_0$, where $n_0$ depends also on the machine (a machine can store correct answers for any finite set of lengths). In (a) the heuristic is deterministic and may err; relative to $O$ no polynomial-size errorless heuristic exists for $L_V$, by~(b). In (c) and (e) the security holds for some $z$ of every large length; this implies the auxiliary-input security of~\cite[Definitions~10--12]{HN22}, which asks for an infinite set of such $z$, and it is not security for a random $z$. Likewise (d) holds for every large $n$, where~\cite[Definition~13]{HN22} asks for infinitely many $n$. The constants $1/3$, $1/7$, $1/10$ are what the proofs give; circuits of size $O(n^22^n)$ that receive $z$ as an input tell $G_z(x)$ from random for every $z$ by trying all seeds. This does not give the items of~\cite[Theorem~4]{HN22} on learning and on meta-complexity, which are not treated here, and it says nothing about unrelativized classes.

\paragraph{Idea of the proof.} The oracle consists of a random oracle, cut into \emph{blocks}, and a second part $Q$ that answers $\Sigma_d$ questions (with $d$ alternating quantifiers) about the random oracle. Every block carries a hidden random \emph{label} $h$ with $\Pr[h\ge j]=1/j$. A query to $Q$ of length $\ell$ is answered truthfully about a modified random oracle in which the blocks of label at least $\ell$ are replaced by fresh random bits. A computation of size $J$ that pads its question to length $\ell$ therefore gets an answer about a world that differs from the true one in a random set containing each reachable block of label at least $J$ with probability $J/\ell$ (blocks of smaller label are never resampled); since the question is a bounded-depth circuit of size $2^{\mathrm{poly}(J)}$ in the bits of the random oracle, its total influence is $\mathrm{poly}(J)$ by Boppana's theorem, and resampling changes the answer with probability at most $(J/\ell)\,\mathrm{poly}(J)$. This gives~(a). On the other hand a circuit of size $s$ can only ask $Q$ questions of length at most $s$, and these do not depend on the blocks of label at least $s$; each block has label at least $s$ with probability $1/s$, and the circuit sees the true bits of such blocks only through its at most $s$ direct V- and R-queries, which gives (b)--(f) by counting arguments. The oracle of~\cite[Sections~4 and~5]{HN22} answers a question restricted by random masks and returns $0$ when the restricted question is undetermined; resampling instead of restricting keeps every question determined, and the argument above works for every depth~$d$.

\paragraph{Proof map.} Lemma~\ref{lem:hybrid} (resampling a random set of blocks changes a function with probability at most the density times its total influence) and Theorem~\ref{thm:boppana} give Proposition~\ref{prop:easy}, which contains~(a) and is used again for~(g). Proposition~\ref{prop:hidden} (every small family of query-bounded algorithms fails to distinguish some table from random; proved in Appendix~\ref{app:hidden}) gives (c), and through it (d), the second part of (b) and the one-way part of (e); it is applied directly for the pseudorandom function in (e) and for (f). The first part of~(b) is proved in Appendix~\ref{app:V}. Item~(g) follows from Proposition~\ref{prop:easy} for a sampler with an oracle in the hierarchy and from the first part of~(b).

\paragraph{Credit and priority.} Question~4, Conjecture~5, and (a) with $\DistNP$ in place of $\DistPH$ together with (b)--(e) at size $2^{an/\log n}$, one oracle for each $a$, are due to Hirahara and Nanashima~\cite[Theorem~4]{HN22} (2022). They stated Conjecture~5 as a conjectured extension to error-prone easiness of Hirahara's theorem~\cite{Hir21} (2021) that $\DistNP\subseteq\AvgP$ implies $\UP\subseteq\mathrm{DTIME}[2^{O(n/\log n)}]$~\cite[p.~25:11]{HN22}. Their~\cite[Theorems~2 and~3]{HN21} (2021) give oracles with $\DistPH\subseteq\AvgP$ and worst-case hardness of learning and of $\UP\cap\mathrm{coUP}$. Earlier oracles separating worst-case from average-case complexity of NP are due to Impagliazzo~\cite{Imp11} (2011) and Watson~\cite{Wat12} (2012). A recent relativization barrier about the hierarchy is~\cite[Theorem~1.3]{GHLLO} (October 2026). The influence bound is Boppana's~\cite{Bop97}. Appendix~\ref{app:hidden} uses the presampling technique~\cite{Unr07,CDGS18}. The proof of~(g) follows~\cite[Proposition~19, Theorem~20]{HS22}; an oracle relative to which a language in coNP has no multi-prover interactive proof is~\cite[Theorem~5.1]{FRS94}. We have not found an earlier statement of an oracle with $\DistPH^O\subseteq\HeurP^O$ and any of (b)--(e), or of item~(f) with a bound $2^{cN}$, $c>0$.

\section{The oracle}\label{sec:oracle}

\paragraph{Blocks.} For $n\ge1$ put $k(n):=2\lfloor n/10\rfloor+8$. The map $n\mapsto n+k(n)$ is strictly increasing. A \emph{V-position of level $n$} is a string $v=xw$ with $x\in\bits^n$ and $w\in\bits^{k(n)}$; it owns $k(n)+3$ \emph{underlying bits}, and its \emph{value} is the AND of these bits. For $z\in\bits^n$ the \emph{table} $T_z$ owns the underlying bits $R(z,x,i)$, $x\in\bits^n$, $i\in\{1,\dots,4n\}$, and $G_z(x):=(R(z,x,1),\dots,R(z,x,4n))$; the first $2n$ bits of $G_z(v)$ are written $(\Gamma^0_z(v),\Gamma^1_z(v))\in\bits^n\times\bits^n$, and for $u,w\in\bits^n$ we put $F_z(u,w):=$ the first bit of $\Gamma_z^{w_n}(\Gamma_z^{w_{n-1}}(\cdots\Gamma_z^{w_1}(u)\cdots))$, the construction of Goldreich, Goldwasser and Micali~\cite{GGM}. A \emph{block} is a V-position or a table, of level $n$; every underlying bit lies in exactly one block, and there are finitely many blocks of each level. For example, for $n=1$ a V-position is a string of length $1+k(1)=9$ owning $11$ underlying bits, and a table $T_z$ owns $2\cdot4=8$ bits. (The constants in $k(n)$ are chosen for Appendix~\ref{app:V}, where $2^{k(n)}=256\cdot2^{2\lfloor n/10\rfloor}$.) A \emph{world} is an assignment of all underlying bits.

\paragraph{Random choices.} The following are mutually independent: the \emph{true world} $W$, in which all underlying bits are uniform and independent; a \emph{label} $h(B)\in\{1,2,\dots\}$ for every block $B$, with $\Pr[h(B)\ge j]=1/j$ for every integer $j\ge1$; and for every $j\ge1$ a \emph{noise world} $Z^{(j)}$, again uniform. For $j\ge1$ the \emph{$j$-th resampled world} $S_j$ agrees with $W$ on every block $B$ with $h(B)<j$ and with $Z^{(j)}$ on every block with $h(B)\ge j$.

\paragraph{Queries.} Fix an encoding of three kinds of queries as binary strings: V-queries, one for each string $v$; R-queries, one for each triple $(z,x,i)$; and Q-queries, one for each string $\psi$ of the form below. The encoding is such that a V-query on a V-position of level $n$, and an R-query on a table of level $n$, has length at least $n$ and at most $8n+16$, and the R-query on $(z,x,i)$ is computed from $z$, $x$ and $i$ by a circuit with $O(n)$ wires (a fixed prefix-free concatenation). Encoding and decoding take polynomial time, and every query is a nonempty string; a string that encodes no query, the empty string among them, is answered $0$. Relative to a world $S$, a V-query on $v$ is answered by the value of $v$ in $S$ if $v$ is a V-position and by $0$ otherwise, and an R-query is answered by the bit $R(z,x,i)$ of $S$.

A \emph{Q-query} is a string $\psi=\langle d,M,y,1^r,1^t\rangle$, where $d\ge1$, $M$ is a deterministic oracle Turing machine, $y$ is a string and $r,t\ge1$; the pairing is computable and decodable in polynomial time, $|\langle d,M,y,1^r,1^1\rangle|$ is bounded by a polynomial in $d+|M|+|y|+r$, and the pairing is chosen so that $|\psi|>t$ and so that increasing $t$ by one increases $|\psi|$ by one, which lets an algorithm pad a question to any prescribed length at least $|\langle d,M,y,1^r,1^1\rangle|$ (Proposition~\ref{prop:easy}). The \emph{level} of $\psi$ is $\ell:=|\psi|$. Define $Q(\psi):=1$ if and only if
\[
\exists u_1\,\forall u_2\cdots \mathsf{Q}_d u_d\in\bits^r:\quad M \text{ accepts } (y,u_1,\dots,u_d) \text{ within } t \text{ steps},
\]
where the V- and R-queries of $M$ are answered relative to the world $S_\ell$ and its Q-queries are answered by $Q$. Within $t$ steps $M$ asks only queries of length at most $t<\ell$, so $Q$ is defined by induction on $\ell$. We write $M^{S_\ell\oplus Q}$ for this way of answering. The oracle is $O:=W\oplus Q$: V- and R-queries are answered relative to the true world, Q-queries by $Q$. Then $G_z(x)$ is computed with $4n$ queries. Let $L_V$ be the set of nonempty strings $x$ such that for some $w\in\bits^{k(|x|)}$ the V-position $xw$ has value $1$ in $W$; it is in $\NP^O$.

Two facts are used throughout.

\begin{itemize}
\item[(F1)] For every $\ell\ge1$, the restriction of $Q$ to queries of length at most $\ell$ is a function of the truncated labels $\min(h(B),\ell)$ of all blocks $B$, of $W$ on the blocks of label less than $\ell$, and of the worlds $Z^{(j)}$ with $j\le\ell$. (Induction on the level $j\le\ell$ of the query: $S_j$ reads $W$ only on blocks with $h<j$, reads $Z^{(j)}$ elsewhere, the set $\{B:h(B)\ge j\}$ is determined by the truncated labels, and $Q$ is consulted only on shorter queries.)
\item[(F2)] A computation all of whose queries have length at most $\ell$ depends on $O$ only through the answers of the true world at the V- and R-queries it asks and through $Q$ on queries of length at most $\ell$. In particular this holds for an oracle circuit of size at most $\ell$, which asks at most $\ell$ nonempty queries, each of length at most $\ell$ (an oracle gate without input wires is the constant $0$).
\end{itemize}

\section{The hierarchy is easy on average with errors}\label{sec:easy}

For a function $F$ on $\bits^{\mathfrak B}$, with $\mathfrak B$ a finite set of bit positions, and $X$ uniform, let $I(F):=\sum_{b\in\mathfrak B}\Pr[F(X)\ne F(X^{\oplus b})]$ be the total influence, where $X^{\oplus b}$ is $X$ with bit $b$ flipped.

\begin{lemma}[resampling a random set of blocks]\label{lem:hybrid}
Let $B_1,\dots,B_K$ be disjoint subsets of a finite set $\mathfrak B$ of bit positions and $F$ a function on $\bits^{\mathfrak B}$. Let $X,Z'$ be independent and uniform on $\bits^{\mathfrak B}$, and let $T\subseteq\{B_1,\dots,B_K\}$ be a random set, independent of $(X,Z')$, whose membership events $[B_k\in T]$ are independent, each of probability at most $\theta$. Let $X^T$ be $X$ with every block $B_k\in T$ overwritten by $Z'_{B_k}$. Then $\Pr[F(X)\ne F(X^T)]\le\frac{\theta}{2}\,I(F)$.
\end{lemma}

\begin{proof}
Put $Y_0:=X$ and let $Y_k$ be $Y_{k-1}$ with block $B_k$ overwritten by $Z'_{B_k}$ if $B_k\in T$, and $Y_k:=Y_{k-1}$ otherwise; then $Y_K=X^T$. The string $Y_{k-1}$ is a function of $X$, of $Z'$ on $B_1,\dots,B_{k-1}$ and of $T\cap\{B_1,\dots,B_{k-1}\}$, so it is independent of the pair $([B_k\in T],Z'_{B_k})$, and it is uniform, because overwriting blocks of a uniform string by independent uniform bits leaves it uniform. Hence $\Pr[F(Y_{k-1})\ne F(Y_k)]=\Pr[B_k\in T]\cdot\Inf_{B_k}(F)$, where $\Inf_B(F)$ is the probability that $F(Y)\ne F(Y')$ for $Y$ uniform and $Y'$ equal to $Y$ with the bits of $B$ replaced by fresh uniform bits. Replacing the bits of $B$ one at a time, each intermediate string being uniform, gives $\Inf_B(F)\le\sum_{b\in B}\Inf_{\{b\}}(F)$, and $\Inf_{\{b\}}(F)=\frac12\Pr[F(Y)\ne F(Y^{\oplus b})]$ because a fresh bit differs from the old one with probability $1/2$. Summing over $k$ gives the claim.
\end{proof}

If $F=(F_1,\dots,F_m)$ has Boolean components then $I(F)\le\sum_iI(F_i)$ by the union bound. A \emph{depth-$D$ circuit} is a layered circuit of alternating unbounded fan-in AND and OR gates over literals, with $D$ layers of gates~\cite[Definition~4.26]{OD}; a circuit with fewer layers is one with $D$ layers after inserting gates of fan-in one, and a circuit of AND and OR gates over literals whose longest path has $D$ gates becomes a depth-$D$ circuit when its size is multiplied by at most $2D$~\cite[remark after Definition~4.27]{OD}. In this section the size of such a circuit is its number of gates.

\begin{theorem}[{Boppana~\cite{Bop97}, in the form of~\cite[Theorem~4.30]{OD}}]\label{thm:boppana}
For every $D\ge2$ there is a constant $c_D$ such that every Boolean function $f$ computed by a depth-$D$ circuit with at most $S\ge2$ gates has $I(f)\le c_D(\log S)^{D-1}$.
\end{theorem}

Item (a) of Theorem~\ref{thm:main} is the case of the next proposition in which the sampler does not use $H$ and $D_m$ is supported on $\bits^m$; then $B(x,|x|,\delta)$ is the algorithm required. The general form is needed in Section~\ref{sec:pcp}.

\begin{proposition}\label{prop:easy}
With probability $1$ the oracle $O$ has the following property, simultaneously for all $L$, $H$ and $\Samp$. Let $L\in\PH^O$ and $H\in\PH^O$, and let $\Samp$ be a randomized polynomial-time oracle machine; let $D_m$ be the distribution of the output of $\Samp^{H\oplus O}(1^m)$. Then there is a deterministic oracle algorithm $B^O(x,m,\delta)$, running in time polynomial in $|x|+m+1/\delta$, with $\Pr_{x\leftarrow D_m}[B^O(x,m,\delta)\ne L(x)]\le\delta$ for every $m\ge1$ and every $\delta\in(0,1)$.
\end{proposition}

\begin{proof}
There are countably many triples of descriptions $(L,H,\Samp)$, so it suffices to fix one and prove the property with probability~$1$. Let $L$ be given by $d\ge1$, a polynomial $q_L$ and a deterministic polynomial-time oracle machine $M_L$: $x\in L$ if and only if $\exists u_1\forall u_2\cdots\mathsf Q_du_d\in\bits^{q_L(|x|)}$ such that $M_L^O(x,u_1,\dots,u_d)$ accepts. Let $H$ be given in the same way by $d_H\ge1$, $q_H$ and $M_H$. All machines carry clocks, so their time bounds hold with every oracle. Let $t_S(m)\ge m$ bound the running time of $\Samp$ on $1^m$; its outputs and its queries to $H$ have length at most $t_S(m)$. Let $J=J(m)$ be a polynomial that bounds $t_S(m)$, the running times of $M_H$ and $M_L$ on inputs $(v,u_1,\dots)$ with $|v|\le t_S(m)$, the numbers $q_H(i),q_L(i)$ for $i\le t_S(m)$, and the length of $\langle d,M_L,x,1^{q_L(|x|)},1^1\rangle$ for $|x|\le t_S(m)$. Every query asked by these computations has length at most $J$.

\emph{The algorithm.} Let $\lambda$ be a constant and $\cE$ a finite set, both fixed below. On input $(x,m,\delta)$: if $m\in\cE$, output $L(x)$ from a finite table when $x$ is in the support of $D_m$, which is finite, and $0$ otherwise; if $|x|>t_S(m)$, output $0$ ($x$ is not in the support of $D_m$). Otherwise let $i:=\lceil\log(1/\delta)\rceil$ and $\ell=\ell(m,i):=2J(m)\,m^{\lambda}8^i$, choose $t\ge J$ such that $\psi:=\langle d,M_L,x,1^{q_L(|x|)},1^t\rangle$ has length exactly $\ell$, and output $Q(\psi)$. Since $8^i\le8/\delta^3$, the running time is polynomial in $m+1/\delta$. As $t\ge J$, the clock does not interrupt $M_L$, so the output is the defining predicate of $L$ at $x$, evaluated with $S_\ell\oplus Q$ in place of $O$.

\emph{One pair $(m,i)$.} The algorithm evaluates $L$ at $x$ in the resampled world $S_\ell$, not in the true world $W$; we show that the two answers agree on the sample with probability close to $1$, because $S_\ell$ differs from $W$ only on blocks of label at least $\ell$. Fix $m$, $i$ and the coins $\rho$ of the sampler, and write $J=J(m)$, $\ell=\ell(m,i)>J$. Let $\cG$ be the $\sigma$-algebra generated by $\min(h(B),J)$ for all blocks $B$, by $W$ on the blocks of label less than $J$, and by $Z^{(j)}$ for $j\le J$. Let $\mathcal X$ be the set of blocks of level at most $J$ and label at least $J$; it is finite and determined by $\cG$. Conditioned on $\cG$: every answer of $Q$ to a query of length at most $J$ is determined, by (F1); the restriction $X$ of $W$ to the bits of $\mathcal X$ is uniform; the events $[h(B)\ge\ell]$, $B\in\mathcal X$, are independent of each other and of $X$, each of probability $\Pr[h\ge\ell\mid h\ge J]=J/\ell$; and $Z^{(\ell)}$ is uniform and independent of all of these. Let $T:=\{B\in\mathcal X:h(B)\ge\ell\}$ and let $X^T$ be $X$ with the blocks of $T$ overwritten by $Z^{(\ell)}$. For an assignment $Y$ of the bits of $\mathcal X$ let $W[Y]$ be the world that equals $Y$ on $\mathcal X$ and $W$ elsewhere. A query of length at most $J$ addresses a block of level at most $J$, so on such queries the true world agrees with $W[X]$, and $S_\ell$ agrees with $W[X^T]$: blocks of label less than $J$ carry $W$ in both, blocks of $\mathcal X\setminus T$ have label less than $\ell$ and carry $W=X$, and blocks of $T$ carry $Z^{(\ell)}$.

For an assignment $Y$ define $x_Y$ as the output of $\Samp(1^m;\rho)$ when its V-, R- and Q-queries are answered by $W[Y]\oplus Q$ and its $H$-queries by the defining predicate of $H$ evaluated with $W[Y]\oplus Q$, and define $\Pi(x';Y)$ as the defining predicate of $L$ at $x'$ evaluated with $W[Y]\oplus Q$. Put $\Phi(Y):=(\hat x_Y,\Pi(x_Y;Y))$, where $\hat x$ is $x$ followed by $1$ and padded with zeros to length $t_S(m)+1$. Then the sample is $x=x_X$, $L(x)=\Pi(x_X;X)$, and the output of the algorithm is $\Pi(x_X;X^T)$. If $\Phi(X)=\Phi(X^T)$ then $x_X=x_{X^T}$ and $\Pi(x_X;X)=\Pi(x_{X^T};X^T)=\Pi(x_X;X^T)$. By Lemma~\ref{lem:hybrid}, with $\theta=J/\ell$,
\begin{equation}\label{eq:err}
\Pr\bigl[B(x,m,\delta)\ne L(x)\mid\cG\bigr]\le\Pr[\Phi(X)\ne\Phi(X^T)]\le\frac{J}{2\ell}\Bigl(\sum_{j}I\bigl((\hat x_Y)_j\bigr)+I\bigl(\Pi(x_Y;Y)\bigr)\Bigr).
\end{equation}

\emph{The components are bounded-depth circuits.} Given $\cG$, every answer to a query of length at most $J$ is a constant, a bit of $Y$, or the AND of at most $k(n)+3\le J+11$ bits of $Y$ and constants. A deterministic computation with at most $J$ such queries and no $H$-queries is therefore a decision tree of depth at most $J(J+11)$ in the bits of $Y$, hence both a DNF and a CNF with at most $2^{J(J+11)}$ terms. The predicate of $H$ at a fixed string $v$ is $d_H$ alternating layers of quantifier gates of fan-in $2^{q_H(|v|)}$ over such trees; writing the trees as DNFs or CNFs according to the last quantifier, it is a circuit $g_v$ of depth $d_H+1$, and so is its negation. The run of the sampler with coins $\rho$ is a decision tree of depth at most $J(J+11)$ whose nodes read a bit of $Y$ or a value $g_v(Y)$. Hence each bit of $\hat x_Y$, and each event $[x_Y=x']$, is an OR over root-to-leaf paths of an AND of literals and of circuits $g_v$ or their negations: a circuit of depth at most $d_H+3$. Likewise $\Pi(x';Y)$ is a circuit of depth $d+1$, and
$\Pi(x_Y;Y)=\bigvee_{x'}\bigl([x_Y=x']\wedge\Pi(x';Y)\bigr)$, over the strings $x'$ of length at most $t_S(m)$, has longest paths of at most $2+\max(d_H+3,d+1)\le d+d_H+4$ gates, so it is a circuit of depth at most $d+d_H+4$. All these circuits have at most $2^{P(m)}$ gates for a polynomial $P$ depending only on the triple. By Theorem~\ref{thm:boppana} the bracket in~\eqref{eq:err} is at most $(t_S(m)+2)\,c\,P(m)^{d+d_H+3}\le m^{\lambda_0}$ for all $m\ge m_0$, with constants $c$, $\lambda_0$, $m_0$ depending only on the triple.

\emph{Conclusion.} Take $\lambda:=\lambda_0+2$. Averaging~\eqref{eq:err} over $\cG$ and $\rho$, the error probability $\mathrm{err}(m,i):=\Pr_{x\leftarrow D_m}[B(x,m,2^{-i})\ne L(x)]$, a random variable depending on the oracle, satisfies $\E[\mathrm{err}(m,i)]\le\frac{J}{2\ell}m^{\lambda_0}=\frac{m^{\lambda_0-\lambda}}{4\cdot8^i}=8^{-i}/(4m^2)$ for $m\ge m_0$. By Markov's inequality $\Pr[\mathrm{err}(m,i)>2^{-i}]\le4^{-i}/m^2$, which is summable over $(m,i)$. By the Borel--Cantelli lemma, with probability $1$ only finitely many pairs $(m,i)$ with $m\ge m_0$ have $\mathrm{err}(m,i)>2^{-i}$. Let $\cE$ consist of the $m<m_0$ and of the $m$ occurring in such a pair. For $m\notin\cE$ and $\delta\in(0,1)$ the algorithm errs with probability at most $2^{-i}\le\delta$, and for $m\in\cE$ it does not err.
\end{proof}

\section{Hidden tables and their consequences}\label{sec:crypto}

The hardness statements rest on one proposition about algorithms that are bounded only in the number and length of their queries. It is stated for a single length $n$; its proof is in Appendix~\ref{app:hidden}.

\begin{proposition}[hidden tables]\label{prop:hidden}
Let $n\ge1$, let $s\ge 8n+16$ and $q\ge4n$ be integers, $K\ge0$ and $\nu\in(0,1)$. Let $\cA$ be a set of at most $2^K$ randomized oracle algorithms with inputs $(z,y)\in\bits^n\times\bits^{4n}$ and outputs in $\bits$, each of which, with every oracle and on every input, asks at most $q$ queries, each of length at most $s$. Put $\hat q:=200\,nq/\nu^2$ and assume
\[
\text{(C1)}\quad \hat q\le\frac{\nu}{10}\,2^n,\qquad\qquad
\text{(C2)}\quad \frac{2^n}{2s}\ \ge\ \frac{400\,\hat q\,\bigl(K+n+\log(10/\nu)\bigr)}{\nu^2}.
\]
Then, over the random oracle $O$,
\[
\Pr\bigl[\text{some } A\in\cA \text{ has } |\adv_z(A)|\ge\nu \text{ for every } z\in\bits^n\bigr]\ \le\ 2^{-n}+e^{-2^n/(8s)}.
\]
\end{proposition}

When $s,q\le n^{O(1)}2^{cn}$, $K\le n^{O(1)}2^{cn}$ and $\nu=2^{-\beta n}$ with $c\ge0$ and $\beta>0$, condition (C1) holds for large $n$ if $c+3\beta<1$ and (C2) holds for large $n$ if $3c+4\beta<1$; the second inequality implies the first. The number of randomized $O$-oracle circuits of size at most $s$ with at most $s$ inputs and at most two output nodes is at most $2^{8s\log s}$ for $s\ge8$, when circuits that differ only in nodes touching no wire that are not outputs, or in the names of the random inputs, are counted once (this changes no output distribution, with every oracle): such a circuit has at most $2s$ nodes that touch a wire, and it is described by the type of each node, for each gate the ordered list of the sources of its wires, and its output nodes, the random inputs being named in order of first use; with $b:=\lceil\log(2s)\rceil$ this takes at most $(4s+3)b+2s+6\le8s\log s$ bits.

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
Fix $c,\beta>0$ with $3c+4\beta<1$. For each $n$ apply Proposition~\ref{prop:hidden} with $s=q:=\lceil2^{cn}\rceil$ (for large $n$ this is at least $8n+16$), with $\cA$ the set of randomized circuits of size at most $s$ on $5n$ inputs, $K:=8s\log s$ and $\nu:=2^{-\beta n}$; a circuit of size at most $s$ asks at most $s$ nonempty queries, each of length at most $s$ (an oracle gate without input wires is the constant $0$). The conditions hold for large $n$, and the bounds $2^{-n}+e^{-2^n/(8s)}$ are summable, so by the Borel--Cantelli lemma, with probability $1$, the statement of (c) holds for $(c,\beta)$ for all large $n$. The statement for $(c,\beta)$ follows from the statement for any $(c',\beta')$ with $c'\ge c$, $\beta'\ge\beta$, and every admissible pair is dominated in this way by an admissible rational pair; intersecting over the countably many rational pairs gives one oracle for all pairs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(d) and of the second part of (b)]
(d) Let $c<1/3$, choose $c'\in(0,1/3)$ with $c'\ge c$ and $\beta\in(0,1/2)$ with $3c'+4\beta<1$, and let $A$ be a circuit of size at most $2^{cn}\le2^{c'n}$ on $4n$ inputs that accepts more than half of $\bits^{4n}$ and no string $G_z(x)$. For $A'(z,y):=A(y)$ and every $z$ we get $\adv_z(A')=0-\Pr_y[A(y)=1]<-1/2$, so $|\adv_z(A')|\ge2^{-\beta n}$ for every $z$; by (c) for $(c',\beta)$ this does not happen for large $n$.

(b) $L_G\in\NP^O$: guess $z,x$ and ask $4n$ queries. Let $\max(c,0)<c'<1/3$ and let $C$ be an errorless heuristic for $L_G$ on $\bits^{4n}$ of size at most $2^{cn}$ with failure probability at most $1/4$. The circuit $A(y):=[C(y)=\mathrm{NO}]$ has size at most $2^{c'n}$ for large $n$. It accepts no string of $L_G$, because $C$ is errorless. It accepts all strings except the at most $2^{4n}/4$ on which $C$ outputs $\bot$ and the at most $2^{2n}$ strings of $L_G\cap\bits^{4n}$, hence more than half of $\bits^{4n}$. This contradicts (d) for large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(e)]
\emph{One-way.} Let $\max(c,0)<c'<1/3$ and $\beta'>0$ with $3c'+4\beta'<1$. For a circuit $I$ of size at most $2^{cn}$ let $A(z,y):=[G_z(I(z,y))=y]$, of size at most $2^{cn}+O(n^2)\le2^{c'n}$. Then $\Pr_x[A(z,G_z(x))=1]$ is the success probability $\mu_z$ of $I$, and $\Pr_y[A(z,y)=1]\le2^{-3n}$, since $A$ accepts only strings in the image of $G_z$. By (c) some $z$ has $\mu_z-2^{-3n}\le|\adv_z(A)|<2^{-\beta'n}$; any $\beta<\min(\beta',3)$ works for large $n$.

\emph{Pseudorandom function.} Recall $\Gamma^0_z,\Gamma^1_z$ and $F_z$ from Section~\ref{sec:oracle}. Picture the binary tree of depth $n$ whose root carries $u$ and in which the children of a node carrying $v$ carry $\Gamma^0_z(v)$ and $\Gamma^1_z(v)$; then $F_z(u,w)$ is the first bit of the value at the leaf $w$. The hybrids below replace the values at depth $i$ by independent uniform values, one node at a time. Let $A$ be a circuit as in (e) of size at most $\sigma:=\lfloor2^{cn}\rfloor$; it asks at most $\sigma$ queries to $g$. For $0\le i\le n$ let $P_i$ be the probability that $A(z)$ outputs $1$ when a query $w$ to $g$ is answered by the first bit of $\Gamma_z^{w_n}(\cdots\Gamma_z^{w_{i+1}}(\rho(w_1\cdots w_i))\cdots)$ for a uniformly random function $\rho:\bits^i\to\bits^n$, sampled as needed. Then $P_0$ and $P_n$ are the two probabilities in (e). For $i<n$ and $0\le j\le\sigma$ let $P_{i,j}$ be the same probability when the prefixes $w_1\cdots w_i$ are numbered in order of first appearance, the two children of each of the first $j$ prefixes receive independent uniform values in $\bits^n$, and the two children of a later prefix $p$ receive $\Gamma^0_z(\rho(p)),\Gamma^1_z(\rho(p))$. Then $P_{i,0}=P_i$ and $P_{i,\sigma}=P_{i+1}$, as at most $\sigma$ prefixes appear. Let $B_A(z,y)$ be the randomized algorithm that draws $(i,j)$ uniformly from $\{0,\dots,n-1\}\times\{1,\dots,\sigma\}$ and runs $A(z)$, answering as for $P_{i,j}$ except that the children of the $j$-th prefix receive the first $2n$ bits of $y$. If $y=G_z(x)$ with $x$ uniform this is the experiment of $P_{i,j-1}$, and if $y$ is uniform it is that of $P_{i,j}$, so
\[
\adv_z(B_A)=\frac{1}{\sigma n}\sum_{i,j}\bigl(P_{i,j-1}-P_{i,j}\bigr)=\frac{P_0-P_n}{\sigma n}.
\]
The algorithm $B_A$ asks the at most $\sigma$ oracle queries of $A$ and at most $2n^2\sigma$ R-queries, each of length at most $\max(\sigma,8n+16)$. Given a rational $c\in(0,1/7)$ (so $\sigma\ge1$) choose $\beta'>c$ with $3c+4\beta'<1$, which is possible because $c<1/7$, and apply Proposition~\ref{prop:hidden} for each large $n$ to $\cA:=\{B_A\}$, $A$ ranging over the circuits above, with $s:=\max(\sigma,8n+16)$, $q:=3n^2\sigma$, $K:=8\sigma\log\sigma$ and $\nu:=2^{-\beta'n}$; the count after Proposition~\ref{prop:hidden} holds for these circuits, with $g$-gates as one more node type. The conditions hold for large $n$ because $3c+4\beta'<1$. By the Borel--Cantelli lemma, with probability $1$, for all large $n$ every $A$ has some $z$ with $|P_0-P_n|=\sigma n\,|\adv_z(B_A)|<n2^{(c-\beta')n}$, which is less than $2^{-\beta n}$ for $\beta:=(\beta'-c)/2$ and large $n$. The statement for $c$ follows from the statement for any larger $c$, so the countably many rational $c\in(0,1/7)$ suffice.
\end{proof}

\section{Conjecture 5 and proof systems}\label{sec:pcp}

\begin{proof}[Proof of Theorem~\ref{thm:main}(f)]
For fixed $n$ and $z$, two given rows of $T_z$ are equal with probability $2^{-4n}$, so some $G_z$ with $z\in\bits^n$ fails to be injective with probability at most $2^n\cdot2^{2n}\cdot2^{-4n}=2^{-n}$. By the Borel--Cantelli lemma, with probability $1$ there is $n_0$ such that $G_z$ is injective for all $z$ of length at least $n_0$. Let $L_U:=\{zy:|z|=n\ge n_0,\ |y|=4n,\ \exists x\in\bits^n\ G_z(x)=y\}$. The machine that rejects if $n<n_0$ and otherwise guesses $x$ and checks $G_z(x)=y$ has at most one accepting path on every input, so $L_U\in\UP^O$.

Let $c\in(0,1/10)$ be rational and let $A$ be a randomized oracle machine with a clock of $2^{cN}$ steps on inputs of length $N$. For each large $n$ apply Proposition~\ref{prop:hidden} to $\cA:=\{A\}$ on inputs of length $N=5n$, with $K:=0$, $\nu:=1/4$ and $s=q:=\lceil2^{5cn}\rceil$: now $\hat q=3200\,nq$, and (C1), (C2) hold for large $n$ because $c<1/10$. With probability $1$, for all large $n$ there is $z\in\bits^n$ with $|\adv_z(A)|<1/4$. If $A$ decided $L_U$ with error probability at most $1/3$ on every input, then for every $z$ of length $n\ge\max(n_0,2)$ we would have $\Pr_x[A(z,G_z(x))=1]\ge2/3$ and $\Pr_y[A(z,y)=1]\le1/3+2^{-3n}$, hence $\adv_z(A)\ge1/3-1/64>1/4$. There are countably many pairs $(A,c)$, and a machine running in time $O(2^{cN})$ runs in time $2^{c'N}$ for every rational $c'\in(0,1/10)$ with $c'>c$ and large $N$, so with probability $1$ no machine of running time $O(2^{cN})$ with $c<1/10$ decides $L_U$.
\end{proof}

By (a), $\DistNP^O\subseteq\HeurP^O$, so (f) contradicts the implication conjectured in~\cite[Conjecture~5]{HN22} for this oracle. The following definition is~\cite[Definition~18]{HS22}, relativized.

\begin{definition}\label{def:pcp}
A randomized polynomial-time oracle algorithm $V$, with access to $O$ and to a second oracle, is a \emph{PCP system for $L$ with honest oracle $H$} (relative to $O$) if $\Pr[V^{O,H}(x)=1]\ge2/3$ for every $x\in L$, and $\Pr[V^{O,\pi}(x)=1]\le1/3$ for every $x\notin L$ and every oracle $\pi$.
\end{definition}

Hirahara and Santhanam~\cite[Theorem~21]{HS22} proved that if every language in $\PH$ has a PCP system with an honest oracle in $\PH$ then $\DistPH\subseteq\mathrm{HeurBPP}$ implies $\DistPH\subseteq\mathrm{AvgBPP}$. Item (g) says that relative to $O$ the hypothesis fails, at $L_V$ or at its complement.

\begin{proof}[Proof of Theorem~\ref{thm:main}(g)]
Suppose $V_0$ and $V_1$ are PCP systems for $L_V$ and for its complement with honest oracles $H_0,H_1\in\PH^O$. Repeating $36n$ times and taking the majority vote, we may assume error probability at most $\varepsilon:=2^{-2n}$ in both conditions on inputs of length $n$, since $e^{-36n/18}\le2^{-2n}$ by Hoeffding's inequality. Let $C^{\pi_0,\pi_1}(x)$ output YES if $V_0^{O,\pi_0}(x)=1$ and $V_1^{O,\pi_1}(x)=0$, output NO if $V_0^{O,\pi_0}(x)=0$ and $V_1^{O,\pi_1}(x)=1$, and output $\bot$ otherwise, as in~\cite[Proposition~19]{HS22}. Then $C^{H_0,H_1}(x)=L_V(x)$ with probability at least $1-2\varepsilon$, and for every pair $(\pi_0,\pi_1)$ the output is \emph{wrong} (YES for $x\notin L_V$ or NO for $x\in L_V$) with probability at most $\varepsilon$: a wrong YES needs $V_0^{O,\pi_0}(x)=1$ with $x\notin L_V$, and a wrong NO needs $V_1^{O,\pi_1}(x)=1$ with $x\in L_V$.

Let $H:=H_0\oplus H_1\in\PH^O$, let $p(n)\ge1$ be a power of two that bounds the number of queries of $C$ to its two oracles and is computable in time polynomial in $n$, and let $D_n$ be the output distribution of the sampler that draws $x\in\bits^n$ uniformly and $a\in\{1,\dots,p(n)\}$ uniformly (with $\log p(n)$ fair coins), runs $C^{H_0,H_1}(x)$ and outputs its $a$-th query to $H$ (a fixed string if it asks fewer than $a$ queries). The sampler uses the oracle $H\oplus O$, so Proposition~\ref{prop:easy} gives a deterministic polynomial-time $B^O(\cdot,n,\delta)$ that differs from $H$ with probability at most $\delta:=1/(16p(n))$ under $D_n$. Let $E(x)$ be $C(x)$ with every query to $H$ answered by $B^O(\cdot,n,\delta)$. The runs of $E(x)$ and $C^{H_0,H_1}(x)$ with the same coins agree unless some query of the latter is answered differently by $B$ and $H$; the expected number of such queries, over $x$ and the coins, is at most $p(n)\delta=1/16$, because each query of the run is the output of the sampler with probability $1/p(n)$ (the $a$-th query for its own index $a$). Hence $E(x)\ne L_V(x)$ with probability at most $1/16+2\varepsilon\le1/8$ over $x$ and the coins, for $n\ge3$. Since $B^O(\cdot,n,\delta)$ is a fixed oracle, for every $x$ the output $E(x)$ is the wrong one of YES, NO with probability at most $\varepsilon$ over the coins. Therefore a fraction at least $1-2^n\varepsilon-1/2>0$ of the coin strings $r$ are such that $E(\cdot\,;r)$ is never wrong on $\bits^n$ and outputs $\bot$ on at most $1/4$ of $\bits^n$. With such an $r$ fixed, $E(\cdot\,;r)$ is an $O$-oracle circuit of size polynomial in $n$ and an errorless heuristic for $L_V$ with failure probability at most $1/4$, which contradicts the first part of (b) for large $n$.
\end{proof}

\appendix

\section{Errorless hardness of the language of V-positions}\label{app:V}

Recall that $x\in L_V$ if and only if some V-position $xw$ has value $1$ in $W$. We prove the first part of Theorem~\ref{thm:main}(b). Fix $n$, large enough for the inequalities below, and write $s:=2^{\lfloor n/10\rfloor}$, $k:=k(n)$, $p:=2^{-k-3}$ and $u:=2^k/(2s)$; then $2^k=256s^2$, $u=128s$ and $pu=1/(16s)$. Circuits output YES, NO or $\bot$.

\paragraph{Conditioning.} Let $\Hid_V$ be the set of V-positions of level $n$ with label at least $s$, and let $\cG_2$ be generated by $\min(h(B),s)$ for all blocks $B$, by $W$ on all blocks outside $\Hid_V$, and by $Z^{(j)}$ for $j\le s$. Write $b_v$ for the value of the V-position $v$ in $W$. Given $\cG_2$ the values $b_v$, $v\in\Hid_V$, are independent, each equal to $1$ with probability $p$. By (F1) and (F2), for a circuit $C$ of size at most $s$ and an input $x$, the computation of $C$ on $x$ is, given $\cG_2$, a decision tree of depth at most $s$ in the variables $b_v$.

For $x\in\bits^n$ let $U(x):=\{xw:xw\in\Hid_V\}$, and let $\mathcal K$ be the set of $x$ for which some $xw\notin\Hid_V$ has value $1$. Call $\cG_2$ \emph{typical} if $u\le|U(x)|\le4u$ for every $x$ and $|\mathcal K|\le2^n/6$. The size $|U(x)|$ is binomial with $2^k$ trials and mean $2u$, so by the Chernoff bounds the first condition fails for a given $x$ with probability at most $e^{-u/4}+e^{-2u/3}$. Each $x$ lies in $\mathcal K$ with probability at most $2^kp=1/8$, independently, so $|\mathcal K|>2^n/6$ has probability at most $e^{-2^n/288}$ by Hoeffding's inequality. Hence $\cG_2$ is not typical with probability at most $2^{n+1}e^{-32s}+e^{-2^n/288}\le2^{-n}$.

Fix a typical $\cG_2$ and let $\Gamma:=\bits^n\setminus\mathcal K$, so $|\Gamma|\ge\frac56 2^n$. For $x\in\Gamma$ we have $x\in L_V$ if and only if $b_v=1$ for some $v\in U(x)$. Let $\Bad:=\Gamma\cap L_V$. The sets $U(x)$ are disjoint, so the events $x\in\Bad$ are independent, each of probability at most $4up=1/(4s)\le1/24$, and $\Pr[|\Bad|>2^n/12\mid\cG_2]\le e^{-2^n/288}$ by Hoeffding's inequality.

\paragraph{One circuit.} Fix a circuit $C$ of size at most $s$ and let $\cE_C$ be the event that $C$ is an errorless heuristic for $L_V$ on $\bits^n$ with failure probability at most $1/4$. On $\cE_C\cap\{|\Bad|\le2^n/12\}$ the set $N_C:=\{x\in\Gamma:C(x)=\mathrm{NO}\}$ has
$|N_C|\ge|\Gamma|-2^n/4-|\Bad|\ge2^n/2$,
since $C$ outputs $\bot$ on at most $2^n/4$ inputs and YES only on inputs in $L_V$.

Consider the following process with $r:=s^3\le2^n/8$ steps, which uses coins independent of the $b_v$. At step $i$ choose $x_i$ uniformly from $\Gamma\setminus\{x_1,\dots,x_{i-1}\}$, evaluate $C(x_i)$, which reveals at most $s$ variables $b_v$, and let $w_i:=1$ if $C(x_i)=\mathrm{NO}$ and $w_i:=0$ otherwise. Let $\Rev$ be the set of positions revealed in the whole process, so $|\Rev|\le rs$, and let the transcript $\tau$ consist of $x_1,\dots,x_r$ and all revealed values. The event that the transcript equals a given $\tau$ is the intersection of an event about the coins with the event that $b_v=\tau(v)$ for the positions revealed in $\tau$; hence, given the transcript, the variables $b_v$ with $v\notin\Rev$ are still independent and equal to $1$ with probability $p$.

\emph{Claim 1: $\Pr[\cE_C\cap\{\sum_iw_i\ge r/8\}\mid\cG_2]\le e^{-7s^2/2048}$.} The sets $U(x_i)$ are disjoint, so at most $|\Rev|/(u/2)\le2rs/u=r/64$ steps have $|U(x_i)\cap\Rev|>u/2$. If $\sum_iw_i\ge r/8$, the set $I^*$ of steps with $w_i=1$ and $|U(x_i)\cap\Rev|\le u/2$ has at least $7r/64$ elements, and for $i\in I^*$ the set $U(x_i)\setminus\Rev$ has at least $u/2$ elements, by typicality. On $\cE_C$, every step with $w_i=1$ has $x_i\notin L_V$, so $b_v=0$ for all $v\in U(x_i)$. Thus the event in the claim implies that the transcript has $\sum_iw_i\ge r/8$ and that at least $(7r/64)(u/2)$ unrevealed variables, in sets determined by the transcript, all vanish. Conditioning on the transcript, the probability is at most $(1-p)^{7ru/128}\le e^{-7rpu/128}=e^{-7s^2/2048}$.

\emph{Claim 2: $\Pr[\cE_C\cap\{|\Bad|\le2^n/12\}\cap\{\sum_iw_i<r/8\}\mid\cG_2]\le e^{-r/128}$.} Fix values of the $b_v$ in $\cE_C\cap\{|\Bad|\le2^n/12\}$. The outputs of $C$ are then fixed, and for every history of the first $i-1$ steps $\Pr[w_i=1\mid\text{history}]\ge(|N_C|-r)/2^n\ge1/4$. By the Azuma--Hoeffding inequality for the sums of $w_j-\Pr[w_j=1\mid\text{history}]$, we get $\Pr[\sum_iw_i<r/8]\le e^{-(r/8)^2/(2r)}=e^{-r/128}$.

\paragraph{All circuits.} There are at most $2^{8s\log s}$ circuits of size at most $s$ on $n$ inputs. By the two claims, for typical $\cG_2$,
\[
\Pr\bigl[\text{some } C \text{ of size at most } s \text{ has } \cE_C\mid\cG_2\bigr]\le2^{8s\log s}\bigl(e^{-7s^2/2048}+e^{-s^3/128}\bigr)+e^{-2^n/288}\le2^{-n}
\]
for large $n$. Adding the probability that $\cG_2$ is not typical, length $n$ admits such a circuit with probability at most $2^{1-n}$, and the Borel--Cantelli lemma finishes the proof.

\section{Proof of the proposition on hidden tables}\label{app:hidden}

Fix $n,s,q,K,\nu,\cA$ as in the proposition. Let $\Hid$ be the set of $z\in\bits^n$ whose table $T_z$ has label at least $s$, and let $\cG_3$ be generated by $\min(h(B),s)$ for all blocks $B$, by $W$ on all blocks except the tables $T_z$ with $z\in\Hid$, and by $Z^{(j)}$ for $j\le s$. Given $\cG_3$, the bits of the hidden tables form a uniform string $\omega\in\bits^{N}$, $N=4n2^n|\Hid|$, and by (F1) and (F2) an algorithm whose queries have length at most $s$ is an algorithm that queries bits of $\omega$, all other answers being fixed. The number $M:=|\Hid|$ is binomial with $2^n$ trials and mean $2^n/s$; call $\cG_3$ \emph{typical} if $M\ge2^n/(2s)$, which fails with probability at most $e^{-2^n/(8s)}$ by the Chernoff bound. Fix a typical $\cG_3$. For a randomized algorithm $A$ write $\adv_z(A,\omega)$ for $\adv_z(A)$ as a function of $\omega$.

\emph{Strategy.} After conditioning, the hidden tables form a uniform string $\omega$, and each algorithm is a query algorithm on $\omega$. For one algorithm, let $\mathfrak E$ be the set of $\omega$ on which its average advantage over the hidden tables, after the sign is removed, is at least $\nu/2$. If $\mathfrak E$ had probability at least $2^{-K-n}$, Lemma~\ref{lem:dense} would split $\mathfrak E$ into pieces on each of which $\omega$ looks uniform outside a few fixed bits; on such a piece the algorithm has almost no advantage on a table that contains no fixed bit (Lemmas~\ref{lem:bitfix} and~\ref{lem:replace}), so its average advantage is below $\nu/2$, a contradiction. A union bound over the at most $2^K$ algorithms finishes the proof.

\paragraph{Removing the absolute value.} For $A\in\cA$ let $\tilde A(z,y)$ draw independent uniform $x_1,\dots,x_{r_0}\in\bits^n$ and $y_1,\dots,y_{r_0}\in\bits^{4n}$, where $r_0:=\lceil64n/\nu^2\rceil$, compute $a:=\frac1{r_0}\sum_j\bigl(A(z,G_z(x_j))-A(z,y_j)\bigr)$ with fresh coins of $A$ in every call, and output $A(z,y)$ if $a\ge0$ and $1-A(z,y)$ otherwise. It asks at most $r_0(2q+4n)+q\le\hat q$ queries, of length at most $s$. As $a$ is independent of the final call, $\adv_z(\tilde A)=(\Pr[a\ge0]-\Pr[a<0])\adv_z(A)$. If $|\adv_z(A)|\ge\nu$ then, by Hoeffding's inequality for $r_0$ independent variables in $[-1,1]$ with mean $\adv_z(A)$, the sign of $a$ differs from that of $\adv_z(A)$ with probability at most $e^{-r_0\nu^2/2}\le e^{-32n}$, so $\adv_z(\tilde A)\ge(1-2e^{-32n})\nu\ge\nu/2$. Consequently
\begin{equation}\label{eq:star}
|\adv_z(A,\omega)|\ge\nu\ \text{ for every } z\in\Hid\quad\Longrightarrow\quad\frac1M\sum_{z\in\Hid}\adv_z(\tilde A,\omega)\ge\frac\nu2 .
\end{equation}

\paragraph{Dense distributions.} Let $[N]$ index the bits of $\omega$. A distribution $Y$ on $\bits^N$ is \emph{$(P,\delta)$-dense with fixed part $(I_0,a_0)$} if $|I_0|\le P$, $Y_{I_0}=a_0$ with probability $1$, and $\Pr[Y_I=b]\le2^{-(1-\delta)|I|}$ for every $I\subseteq[N]\setminus I_0$ and every $b\in\bits^I$: outside the fixed part, every pattern on $I$ has at most $2^{\delta|I|}$ times its uniform probability.

\begin{lemma}\label{lem:dense}
Let $\mathfrak A\subseteq\bits^N$ with $|\mathfrak A|\ge2^{N-K'}$ and let $\delta,\gamma\in(0,1)$. Then $\mathfrak A$ contains disjoint subsets $\mathfrak A_1,\dots,\mathfrak A_t$ with $|\mathfrak A\setminus\bigcup_j\mathfrak A_j|\le\gamma|\mathfrak A|$ such that the uniform distribution on each $\mathfrak A_j$ is $(P,\delta)$-dense for $P:=(K'+\log(1/\gamma))/\delta$.
\end{lemma}

\begin{proof}
Put $\mathfrak B_0:=\mathfrak A$. While $|\mathfrak B_t|>\gamma|\mathfrak A|$, let $X_t$ be uniform on $\mathfrak B_t$; among the pairs $(I,a)$ with $I\ne\emptyset$ and $\Pr[(X_t)_I=a]>2^{-(1-\delta)|I|}$ choose one with $|I|$ maximal, and take $I=\emptyset$ if there is none. Put $\mathfrak A_{t+1}:=\{\omega\in\mathfrak B_t:\omega_I=a\}$, a nonempty set, and $\mathfrak B_{t+1}:=\mathfrak B_t\setminus\mathfrak A_{t+1}$. The process stops since the sets $\mathfrak B_t$ strictly decrease. Let $Y$ be uniform on $\mathfrak A_{t+1}$. If some nonempty $I'\subseteq[N]\setminus I$ and $b$ had $\Pr[Y_{I'}=b]>2^{-(1-\delta)|I'|}$, then $\Pr[(X_t)_{I\cup I'}=(a,b)]=\Pr[(X_t)_I=a]\Pr[Y_{I'}=b]>2^{-(1-\delta)(|I|+|I'|)}$, contradicting the maximality of $|I|$ (or, if $I=\emptyset$, the absence of such pairs). Finally $2^{N-|I|}\ge|\mathfrak A_{t+1}|\ge2^{-(1-\delta)|I|}|\mathfrak B_t|>2^{-(1-\delta)|I|}\gamma2^{N-K'}$, so $\delta|I|<K'+\log(1/\gamma)$.
\end{proof}

\begin{lemma}\label{lem:bitfix}
Let $Y$ be $(P,\delta)$-dense with fixed part $(I_0,a_0)$, and let $U$ be uniform on $\{\omega:\omega_{I_0}=a_0\}$. For a randomized algorithm that asks at most $q'$ queries to $\omega$ and every event $\cE$ determined by its coins and the answers, $\Pr_Y[\cE]\le2^{\delta q'}\Pr_U[\cE]$.
\end{lemma}

\begin{proof}
Fix the coins. A sequence $\tau$ of answers occurs exactly when $\omega$ agrees with $\tau$ on the positions queried along $\tau$. Answers inside $I_0$ are the same under $Y$ and $U$; if $\tau$ is consistent with $a_0$ and $I(\tau)$ is the set of queried positions outside $I_0$, of size at most $q'$, then $\tau$ has probability at most $2^{-(1-\delta)|I(\tau)|}\le2^{\delta q'}2^{-|I(\tau)|}$ under $Y$ and exactly $2^{-|I(\tau)|}$ under $U$. Sum over the $\tau$ in $\cE$ and average over the coins.
\end{proof}

\begin{lemma}\label{lem:replace}
Let $U$ be as in Lemma~\ref{lem:bitfix} and let $z\in\Hid$ be such that $T_z$ contains no position of $I_0$. Then every randomized algorithm $A$ asking at most $q'$ queries has $|\E_U[\adv_z(A,\omega)]|\le q'/2^n$.
\end{lemma}

\begin{proof}
Under $U$ the table $T_z$ is uniform and independent of the rest of $\omega$. Let $x\in\bits^n$ and $y\in\bits^{4n}$ be uniform and independent of $\omega$ and of the coins, and let $\omega'$ be $\omega$ with row $x$ of $T_z$ replaced by $y$. Then $(\omega',y)$ has the distribution of $(\omega,G_z(x))$, so $\Pr[A^{\omega}(z,G_z(x))=1]=\Pr[A^{\omega'}(z,y)=1]$. The runs $A^{\omega'}(z,y)$ and $A^{\omega}(z,y)$ coincide unless the latter queries row $x$ of $T_z$; it touches at most $q'$ rows, and $x$ is independent of it, so this has probability at most $q'/2^n$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:hidden}]
Fix $A\in\cA$, let $\mathfrak E:=\{\omega:\frac1M\sum_{z\in\Hid}\adv_z(\tilde A,\omega)\ge\nu/2\}$ and suppose $\Pr[\mathfrak E]\ge2^{-K'}$ with $K':=K+n$. Apply Lemma~\ref{lem:dense} to $\mathfrak E$ with $\delta:=\nu/(40\hat q)$ and $\gamma:=\nu/10$; then $P=40\hat q(K+n+\log(10/\nu))/\nu$, and $P/M\le\nu/10$ by (C2) and typicality. Fix a piece, let $Y$ be uniform on it, with fixed part $(I_0,a_0)$, and let $U$ be as in Lemma~\ref{lem:bitfix}. Write $\adv_z(\tilde A,\omega)=p^1_z(\omega)-p^0_z(\omega)$ with $p^1_z:=\Pr[\tilde A^\omega(z,G_z(x))=1]$ and $p^0_z:=\Pr[\tilde A^\omega(z,y)=1]$. Now $\E_Y[p^1_z]$ is the probability of an event determined by the coins and answers of the procedure that draws $x$, reads $G_z(x)$ and runs $\tilde A$, which asks at most $\hat q+4n\le2\hat q$ queries; and $\E_Y[1-p^0_z]$ concerns at most $\hat q$ queries. By Lemma~\ref{lem:bitfix}, as $2^{t}-1\le t$ for $t\in[0,1]$ and $2\delta\hat q=\nu/20$,
\[
\E_Y[p^1_z]\le\E_U[p^1_z]+\frac\nu{20},\qquad\E_Y[p^0_z]\ge\E_U[p^0_z]-\frac\nu{20},\qquad\text{so}\quad\E_Y[\adv_z]\le\E_U[\adv_z]+\frac\nu{10}.
\]
At most $|I_0|\le P$ tables contain a position of $I_0$, and for these $\adv_z\le1$; for every other $z\in\Hid$, Lemma~\ref{lem:replace} gives $\E_U[\adv_z]\le\hat q/2^n\le\nu/10$ by (C1). Hence $\frac1M\sum_{z}\E_Y[\adv_z]\le P/M+\nu/10+\nu/10\le3\nu/10$. The uniform distribution on $\mathfrak E$ is a mixture of the pieces, with total weight at least $1-\gamma$, and of a remainder of weight at most $\gamma$ on which the average advantage is at most $1$; so its expected average advantage is at most $3\nu/10+\nu/10<\nu/2$, although the average advantage is at least $\nu/2$ everywhere on $\mathfrak E$. This contradiction shows $\Pr[\mathfrak E]<2^{-K-n}$. By the union bound over $\cA$ and by~\eqref{eq:star}, for typical $\cG_3$ the probability that some $A\in\cA$ has $|\adv_z(A)|\ge\nu$ for every $z\in\Hid$ is at most $2^{-n}$. Adding the probability that $\cG_3$ is not typical proves the proposition; note that the $z$ obtained lies in $\Hid$.
\end{proof}

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. The proofs have not been refereed; the checks that were made are described in the AI use statement. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & No\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the work and is responsible for this note. The question is Hirahara and Nanashima's. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 and Claude Sonnet 5.5 found and proved the theorems, building on an earlier construction by Claude Fable 5.2, and Claude Fable 5.2 wrote this text from those proofs. Separate Claude instances re-derived an earlier version of the proofs and read this version, and an OpenAI model, through the Codex command-line tool, checked the proofs of this version and parts of earlier versions and searched the literature for prior statements of the results; the repairs found are applied. These checks are not peer review.


{\footnotesize
\begin{thebibliography}{99}
\bibitem{Bop97} R.~B.~Boppana, \emph{The average sensitivity of bounded-depth circuits}, Inform.\ Process.\ Lett.\ 63(5) (1997), 257--261.
\bibitem{CDGS18} S.~Coretti, Y.~Dodis, S.~Guo and J.~Steinberger, \emph{Random oracles and non-uniformity}, in: EUROCRYPT 2018, Lecture Notes in Comput.\ Sci.\ 10820, Springer, 2018, 227--258.
\bibitem{FRS94} L.~Fortnow, J.~Rompel and M.~Sipser, \emph{On the power of multi-prover interactive protocols}, Theoret.\ Comput.\ Sci.\ 134 (1994), 545--557.
\bibitem{GGM} O.~Goldreich, S.~Goldwasser and S.~Micali, \emph{How to construct random functions}, J.\ ACM 33(4) (1986), 792--807.
\bibitem{GHLLO} H.~Goldberg, J.~Hu, Z.~Lu, J.~Lyu and I.~C.~Oliveira, \emph{The gap between average-case and worst-case complexity}, arXiv:2610.19162v1, 13 October 2026.
\bibitem{Hir21} S.~Hirahara, \emph{Average-case hardness of NP from exponential worst-case hardness assumptions}, in: 53rd Annual ACM Symposium on Theory of Computing (STOC 2021), 2021; ECCC TR21-058.
\bibitem{HN21} S.~Hirahara and M.~Nanashima, \emph{On worst-case learning in relativized Heuristica}, in: 62nd IEEE Symposium on Foundations of Computer Science (FOCS 2021), 761 ff., doi:10.1109/FOCS52979.2021.00078; ECCC TR21-161, 2021.
\bibitem{HN22} S.~Hirahara and M.~Nanashima, \emph{Finding errorless Pessiland in error-prone Heuristica}, in: 37th Computational Complexity Conference (CCC 2022), LIPIcs 234, 25:1--25:28, 2022.
\bibitem{HS22} S.~Hirahara and R.~Santhanam, \emph{Errorless versus error-prone average-case complexity}, in: 13th Innovations in Theoretical Computer Science Conference (ITCS 2022), LIPIcs 215, 84:1--84:23, 2022.
\bibitem{Imp11} R.~Impagliazzo, \emph{Relativized separations of worst-case and average-case complexities for NP}, in: 26th IEEE Conference on Computational Complexity (CCC 2011), 104--114.
\bibitem{OD} R.~O'Donnell, \emph{Analysis of Boolean Functions}, Cambridge University Press, 2014; arXiv:2105.10386.
\bibitem{Unr07} D.~Unruh, \emph{Random oracles and auxiliary input}, in: Advances in Cryptology -- CRYPTO 2007, Springer, 2007, 205--223.
\bibitem{Wat12} T.~Watson, \emph{Relativized worlds without worst-case to average-case reductions for NP}, ACM Trans.\ Comput.\ Theory 4(3), 2012.
\end{thebibliography}
}
\end{document}